\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\aidisclosure}{The author used agentic AI tools developed by OpenAI and Anthropic to carry out their research strategy and assist with Lean formalisation and manuscript preparation. The author takes full responsibility for the content.}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\usepackage{hyperref}
\title[Nonuniform graphical designs of fixed index]{An infinite family of nonuniform graphical designs: counterexamples to Chouinard's conjecture}
\author{Aran S. Ziegler}
\thanks{Version 1, 31 December 2026. ORCID: \href{https://orcid.org/0009-0004-8313-9696}{0009-0004-8313-9696}. CC BY 4.0. DOI: \href{https://doi.org/10.5281/zenodo.25827989}{\nolinkurl{10.5281/zenodo.25827989}}.}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{aran@ziegler.co.nz}
\begin{document}
\begin{abstract}
Chouinard conjectured that for any fixed positive index there are only finitely many nontrivial simple graphical $t$-wise balanced designs of strength greater than one. Chee recently proved the restriction to uniform block sizes, leaving the general mixed-size problem open. We disprove the original conjecture: for every $n\geq6$ there is a simple graphical design on the edges of $K_n$ of strength $t=\binom n2-9$, index nine, and block sizes $t+1$ and $t+2$. Neither size layer is complete. The construction balances the two layers by counting small complements of blocks according to the presence of a complete graph on four vertices. The entire fixed-index-nine theorem is formalised in Lean 4.
\end{abstract}
\maketitle
\section{Introduction}
Let $X=E(K_n)$, the set of unordered pairs of an $n$-element vertex set, and let $v=|X|=\binom n2$. A simple $t$-wise balanced design of type $t$-$(v,K,\lambda)$ is a set $\mathcal B$ of subsets of $X$, each of size in $K$, such that every $t$-element subset of $X$ is contained in exactly $\lambda$ members of $\mathcal B$. It is \emph{graphical} if $\mathcal B$ is invariant under the action on $X$ induced by every permutation of the vertices. Following the restrictions in Chouinard, Kramer and Kreher \cite{CKK}, we consider designs with no repeated blocks, no blocks of size $t$, and no complete size layer: for every $k>t$ the family does not contain all $k$-element subsets of $X$.

Chouinard, Kramer and Kreher \cite{CKK} determined the designs of indices one and two. The finiteness question for a fixed index was first recorded in print by Chee \cite[p.~206, Conjecture~1]{C91}, who attributes it to Chouinard. Under the foregoing conventions and with $t>1$, the conjecture asserts finiteness with respect to all parameters other than a fixed $\lambda$. Chouinard \cite{C96} established the bound $n<2t+\lambda+4$ when $t>1$, giving finiteness once the strength is also fixed. Chee and Kaski \cite[Conjecture~1.2]{CK08} restated the uniform version. Chee \cite[Theorem~1.1]{C26} proved finiteness for the case when $K$ is a singleton, leaving the general mixed-size version open.

Allowing two successive block sizes suffices to obtain unbounded strength at a single index. Taking complements reduces the balance equation to a count in an arbitrary nine-edge graph. A copy of $K_4$ permits an exchange between the two block layers without changing that count.

\begin{samepage}\begin{theorem}\label{thm:main}
For every $n\geq6$, there is a nontrivial simple graphical $t$-wise balanced design of type
\[
 t\text{-}\left(\binom n2,\{t+1,t+2\},9\right),\qquad t=\binom n2-9.
\]
Both block sizes occur, but neither size layer is complete. In particular, the original Chouinard conjecture is false.
\end{theorem}\end{samepage}

This does not contradict the theorem for uniform designs in \cite{C26}: both layers in our family are essential.
\section{Construction}
For a set $D\subseteq X$, let $P(D)$ be the following condition:
\begin{itemize}
\item $|D|=7$ and $D$ contains the six edges of a copy of $K_4$; or
\item $|D|=8$ and $D$ contains no copy of $K_4$.
\end{itemize}
Define
\[
 \mathcal B=\{X\setminus D:D\subseteq X,\ P(D)\}.
\]
This is a set of blocks, not a multiset. The condition $P$ depends only on the isomorphism type of the graph with edge set $D$, so $\mathcal B$ is graphical. Complementation is a bijection, and its two layers have sizes $v-7=t+2$ and $v-8=t+1$.

Two different copies of $K_4$ share at most three edges, since their vertex sets share at most three vertices. Their union thus has at least nine edges. It follows that any edge set of size at most eight contains at most one $K_4$.

\begin{lemma}\label{lem:nine}
In any nine-element edge set $Q$, there are exactly nine subsets satisfying $P$.
\end{lemma}
\begin{proof}
For each edge $e\in Q$, consider the eight-edge set $Q\setminus\{e\}$. If this contains no $K_4$, associate to $e$ the set $Q\setminus\{e\}$ itself. Otherwise, let $C$ be the edge set of its unique $K_4$ and associate to $e$ the set $C\cup\{e\}$. The latter has size seven and contains $K_4$, so both choices satisfy $P$.

Conversely, an eight-edge subset satisfying $P$ identifies its unique omitted edge $e$. A seven-edge subset satisfying $P$ contains a unique $K_4$ with edge set $C$, and identifies $e$ as its unique edge outside $C$. Since $C\subseteq Q\setminus\{e\}$ and that eight-edge set cannot contain a second $K_4$, it is indeed the output assigned to $e$. These operations are inverse. There are therefore exactly $|Q|=9$ selected subsets.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $T\subseteq X$ have cardinality $t$ and put $Q=X\setminus T$. Then $|Q|=9$, and $T\subseteq X\setminus D$ holds precisely when $D\subseteq Q$. Lemma~\ref{lem:nine} proves that $T$ belongs to exactly nine distinct blocks. As $T$ was arbitrary, the balance condition holds.

To check nontriviality, embed a $K_4$ and a $K_{3,3}$ in $K_n$ (not necessarily vertex-disjoint). Adjoining one or two edges to the six edges of $K_4$ gives sets of seven and eight edges containing a $K_4$. Taking seven or eight of the nine edges of $K_{3,3}$ gives sets of the same sizes avoiding every $K_4$. The rule $P$ selects one kind and omits the other in each size layer. Thus each of the two layers of complements is nonempty and incomplete, and all other layers are empty. Since $v\geq15$, we have $t\geq6$ and all blocks have size strictly between $t$ and $v$. Finally, $t=\binom n2-9$ increases without bound as $n$ increases. The resulting designs cannot belong to a finite catalogue, even up to isomorphism, since strength is preserved by isomorphism.
\end{proof}
\section{Formal verification}
The accompanying Lean 4 development proves the construction for arbitrary $n\geq6$, rather than testing a finite range. In particular, the exact ground-set cardinality, the nine-element bijection of Lemma~\ref{lem:nine}, simplicity, graphical invariance, the nonempty and incomplete layers, and the unboundedness of the strength are all established. The endpoints \texttt{Chouinard.family}, \texttt{Chouinard.unbounded}, and \texttt{Chouinard.noFiniteCatalogue} are checked with Lean 4.19.0 using only its initial library. Independent local execution of the frozen source on the same verified Lean runtime replayed all 127 declarations with no exclusions; the theorem audits use only the standard Lean axioms. The accompanying source, replay script and log record the exact version and verification scope.

The elementary argument above is independent of search or enumeration. No minimum-index claim is made.
\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying archive contains the Lean 4 development, exact source inventory, reproduction instructions and verification logs, available with this manuscript at \href{https://doi.org/10.5281/zenodo.25827989}{\nolinkurl{10.5281/zenodo.25827989}}.
\backmattersection{Use of AI tools}
\aidisclosure


\begin{thebibliography}{9}
\bibitem{CKK} L.~G. Chouinard II, E.~S. Kramer and D.~L. Kreher, Graphical $t$-wise balanced designs, \emph{Discrete Math.} \textbf{46} (1983), 227--240. \href{https://doi.org/10.1016/0012-365X(83)90117-6}{doi:10.1016/0012-365X(83)90117-6}.
\bibitem{C91} Y.~M. Chee, Graphical $t$-designs with block sizes three and four, \emph{Discrete Math.} \textbf{91} (1991), 201--206. \href{https://doi.org/10.1016/0012-365X(91)90111-E}{doi:10.1016/0012-365X(91)90111-E}.
\bibitem{C96} L.~G. Chouinard II, Bounding graphical $t$-wise balanced designs, \emph{Discrete Math.} \textbf{159} (1996), 261--263. \href{https://doi.org/10.1016/0012-365X(95)00117-F}{doi:10.1016/0012-365X(95)00117-F}.
\bibitem{CK08} Y.~M. Chee and P.~Kaski, An enumeration of graphical designs, \emph{J. Combin. Des.} \textbf{16} (2008), 70--85. \href{https://doi.org/10.1002/jcd.20137}{doi:10.1002/jcd.20137}.
\bibitem{C26} Y.~M. Chee, Chouinard's conjecture for graphical $t$-designs, \href{https://arxiv.org/abs/2608.21846}{arXiv:2608.21846} (2026), version 1.
\end{thebibliography}
\end{document}